\documentclass[11pt,reqno]{amsart}

\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{hidelinks,pdfauthor={Yuchen Ding, Huixi Li, Zhixin Liu, Yu-Chen Sun, Lilu Zhao},
  pdfsubject={Number theory (MSC 2020: 11P32, 11N36, 11P55, 11B30)},
  pdfkeywords={Prime squares, Gaussian integers, half-dimensional sieve, Gowers norms},
  pdftitle={Two additive problems with prime squares}}

\allowdisplaybreaks
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\1}{\mathbf 1}
\newcommand{\Sg}{\mathfrak S}
\newcommand{\eps}{\varepsilon}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\bv}{\mathbf v}
\newcommand{\bu}{\mathbf u}
\newcommand{\bx}{\mathbf x}
\newcommand{\by}{\mathbf y}
\newcommand{\bh}{\mathbf h}
\newcommand{\br}{\mathbf r}
\newcommand{\cP}{\mathcal P}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\cV}{\mathcal V}
\newcommand{\cB}{\mathcal B}
\newcommand{\cS}{\mathcal S}
\newcommand{\cR}{\mathcal R}
\newcommand{\pr}{\vartheta}
\newcommand{\Sm}{\Lambda_{\mathrm S}}

\makeatletter
\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}
\makeatother

\newcommand{\cA}{\mathcal A}
\newcommand{\cD}{\mathcal D}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cT}{\mathcal T}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cX}{\mathcal X}
\newcommand{\cW}{\mathcal W}
\newcommand{\vol}{\operatorname{area}}
\newcommand{\Norm}{\operatorname{N}}
\newcommand{\sign}{\operatorname{sgn}}
\newcommand{\diff}{\mathop{}\!\mathrm d}

\newcommand{\cM}{\mathcal M}

\title[Two additive problems with prime squares]
      {Two additive problems with prime squares}
\DeclareRobustCommand{\affiliationlayout}[1]{%
  \raggedright\parindent=\normalparindent
  \hangindent=\dimexpr\parindent+.65em\relax
  \makebox[.65em][l]{\textsuperscript{#1}}}
\author[Y. Ding]{Yuchen Ding\textsuperscript{1}}
\thanks{\affiliationlayout{1}School of Mathematical Sciences, Yangzhou University,
Yangzhou, China, and HUN-REN Alfr\'ed R\'enyi Institute of Mathematics,
Budapest, Hungary. Email~\mbox{\href{mailto:ycding@yzu.edu.cn}{ycding@yzu.edu.cn}}.}
\author[H. Li]{Huixi Li\textsuperscript{2}}
\thanks{\affiliationlayout{2}School of Mathematical Sciences and LPMC,
Nankai University, Tianjin, China. Email~\mbox{\href{mailto:lihuixi@nankai.edu.cn}{lihuixi@nankai.edu.cn}}.}
\author[Z. Liu]{Zhixin Liu\textsuperscript{3}}
\thanks{\affiliationlayout{3}School of Mathematics,
Tianjin University, Tianjin, China. Email~\mbox{\href{mailto:zhixinliu@tju.edu.cn}{zhixinliu@tju.edu.cn}}.}
\author[Y.-C. Sun]{Yu-Chen Sun\textsuperscript{4}}
\thanks{\affiliationlayout{4}School of Mathematics, University of Bristol,
Bristol, England. Email~\mbox{\href{mailto:yuchensun93@163.com}{yuchensun93@163.com}}.}
\author[L. Zhao]{Lilu Zhao\textsuperscript{5}}
\thanks{\affiliationlayout{5}School of Mathematical Science,
University of Science and Technology of China, Hefei, China. Email~\mbox{\href{mailto:zhaolilu@ustc.edu.cn}{zhaolilu@ustc.edu.cn}}.}
\date{}

\begin{document}
\begin{abstract}
We give the proofs of two results on sums of prime squares.
Every sufficiently large integer $N\equiv4\pmod{24}$ is a sum of
four distinct prime squares in $\gg N/(\log N)^C$ ways.
For every fixed $B>0$ and every sufficiently large $N\equiv1,3\pmod6$,
there are $\gg_B N/(\log N)^{C(B)}$ primes $p\in(N/3,N/2]$ for which
$N-p$ is a sum of two distinct prime squares in at least $(\log N)^B$
ways.
\end{abstract}
\maketitle

\section{Introduction}

By Lagrange's four-square theorem \cite{Lagrange}, every positive
integer $N$ has a representation
\begin{equation}\label{eq:lagrange}
 N=x_1^2+x_2^2+x_3^2+x_4^2,\qquad x_1,x_2,x_3,x_4\in\Z.
\end{equation}
The corresponding Waring--Goldbach problem is to show that the
equation
\begin{equation}\label{eq:main}
 N=p_1^2+p_2^2+p_3^2+p_4^2
\end{equation}
is soluble in primes for every sufficiently large $N\equiv4\pmod{24}$.
The congruence condition is necessary if all four primes exceed $3$,
since $p^2\equiv1\pmod{24}$ for every prime $p>3$.

Let $E_4(X)$ denote the number of positive integers $N\le X$ with
$N\equiv4\pmod{24}$ for which \eqref{eq:main} has no solution in
primes. Kumchev and Zhao \cite[Theorem~1.1]{KZ} proved that
\[
 E_4(X)\ll X^{11/32}.
\]

Another approach is to allow almost prime variables in
\eqref{eq:lagrange}. Write $\Omega(m)$ for the number of prime factors
of $m$, counted with multiplicity, and put
$P_r=\{m\in\Z_{\ge1}:\Omega(m)\le r\}$.
For every sufficiently large $N\equiv4\pmod{24}$, Br\"udern and
Fouvry \cite{BF} obtained a solution of \eqref{eq:lagrange} with
$x_1,x_2,x_3,x_4\in P_{34}$. Tsang and Zhao \cite[Theorem~1.2]{TZ} reduced
$34$ to $4$. Ching \cite{ChingFour} showed that one may take
\[
 x_1,x_2,x_3\in P_3,\qquad x_4\in P_4.
\]
With $x_1$ prime, Heath-Brown and Tolev \cite[Theorem~1]{HBT} obtained
$x_2,x_3,x_4\in P_{101}$, and Tsang and Zhao \cite[Theorem~1.1]{TZ} obtained
$x_2,x_3,x_4\in P_5$. If in addition $x_2\in P_2$, Ching \cite{Ching}
obtained $x_3x_4\in P_{182}$ and Tian \cite{Tian} improved this to
$x_3x_4\in P_{169}$. See also Cai \cite{Cai} for earlier results.

Write $r_2(n)=\#\{(a,b)\in\Z^2:a^2+b^2=n\}$. With two prime
variables we have
\begin{equation}\label{eq:four}
 N=p_1^2+p_2^2+A^2+B^2.
\end{equation}
For all sufficiently large $N\not\equiv0,1,5\pmod8$, Greaves
\cite[p.~258]{Greaves} proved that
\[
 \#\{(p_1,p_2):p_1,p_2\le\sqrt N/2,\
                r_2(N-p_1^2-p_2^2)>0\}
 \gg\frac{N}{(\log N)^{5/2}}.
\]
Shields \cite{Shields} and Plaksin \cite{Plaksin} obtained asymptotic
formulae for the number of representations in \eqref{eq:four}.
For two binary quadratic forms see Koval'chik \cite{Kovalchik} and
Plaksin \cite{Plaksin2}.

As Heath-Brown and Tolev \cite[after Theorem~2]{HBT}
pointed out, the difficulty in taking $A,B\in P_r$ for some absolute
$r$ is to control the prime divisors of $A$ and $B$ simultaneously.
This problem was recently solved by Sun \cite[Theorem~1.1]{Sun}.
More precisely, Sun proved that there is an absolute constant
$\alpha>0$ such that, for every sufficiently large $N\equiv4\pmod{24}$,
\eqref{eq:four} has a solution in distinct primes $p_1,p_2$ and
positive integers $A,B$ with
\[
 P^-(AB)>N^\alpha,\qquad p_1p_2AB\ \text{is squarefree}.
\]
Here $P^-(m)$ denotes the least prime factor of $m$, with
$P^-(1)=\infty$.

Our first result shows that $A$ and $B$ can both be taken to be
primes. Let $R_4(N)$ denote the number of ordered quadruples of
distinct primes satisfying \eqref{eq:main}.

\begin{theorem}\label{thm:main}
There is an absolute constant $C>0$ such that, for every sufficiently
large integer $N\equiv4\pmod{24}$, we have
\[
 R_4(N)\gg\frac{N}{(\log N)^C}.
\]
\end{theorem}

We next consider the equation
\begin{equation}\label{eq:problem}
 N=p+q^2+r^2
\end{equation}
in primes $p,q,r$. If $p,q,r>3$, then $N\equiv1,3\pmod6$. Let
$E_3(X)$ denote the number of integers $1\le N\le X$ in these
two residue classes for which \eqref{eq:problem} has no solution.
Li \cite[p.~1]{Li} proved that $E_3(X)\ll_\eps X^{5/14+\eps}$.

Blomer, Grimmelt, Li and Rydin Myerson \cite[Theorem~1.1]{BGLM}
proved that there is an absolute constant $\beta>0$ such that
every sufficiently large $N\equiv1,3\pmod6$ has a representation
\[
 N=p+A^2+B^2,\qquad P^-(AB)>N^\beta ,
\]
where $p$ is prime and $A,B$ are positive integers. Sun
\cite[Remark~1.2]{Sun} observed that his argument for \eqref{eq:four}
also gives this existence result.

For $m\ge1$ put
\[
 R_2(m)=\#\{(q,r):q<r,\ q,r\text{ prime},\ q^2+r^2=m\}.
\]
We obtain the following result.

\begin{theorem}\label{thm:mixed}
Let $B>0$ be fixed. There is a constant $C=C(B)>0$ such that,
for every sufficiently large $N\equiv1,3\pmod6$,
\[
 \#\{p:N/3<p\le N/2,\ p\text{ prime},\
                   R_2(N-p)\ge(\log N)^B\}\gg_B\frac N{(\log N)^C}.
\]
In particular, \eqref{eq:problem} has a solution in distinct primes.
\end{theorem}

\begin{remark}
Both lower bounds hold if we require all the primes to exceed
$N^\alpha$, where $0<\alpha<1/2$ is fixed. Indeed, by
\cite[Theorems~278 and~315]{HW},
$r_2(m)\le4\tau(m)\ll_\eps m^\eps$ for $m\ge1$, where $\tau$ is
the divisor function. In Theorem~\ref{thm:main} at most
\[
 4\sum_{p\le N^\alpha}\ \sum_{1\le a<\sqrt{N-p^2}}
        r_2(N-p^2-a^2)\ll_\eps N^{1/2+\alpha+\eps}
\]
quadruples are lost. In Theorem~\ref{thm:mixed} at most
$N^{1/2+\alpha}$ primes $p$ have even one representation with
$q<r$ and $q\le N^\alpha$, since $q,r$ determine $p$.
\end{remark}

\subsection{Outline of the proofs}
Sun \cite[(2.9)--(2.11)]{Sun} first finds primes $p_1,p_2$ for which
\[
 N-p_1^2-p_2^2=2H(a^2+b^2),
\]
where $H$ is a product of distinct primes congruent to $1$ modulo $4$.
Varying $\gamma\in\Z[i]$ of norm $H$ in
$A+iB=(1+i)\gamma(a+ib)$ gives several choices for $A,B$.
We use this freedom to average a product of two prime weights.

\smallskip
\noindent\textit{Step 1. Constructing representations.}
Let $H,K$ be coprime products of $k$ distinct primes congruent to
$1$ modulo $4$. For Theorem~\ref{thm:main} consider
\begin{equation}\label{eq:base}
 H(a^2+b^2)+K(c^2+d^2)=N.
\end{equation}
Taking $\gamma,\delta\in\Z[i]$ of norms $H,K$, respectively, put
\begin{equation}\label{eq:map}
 x_1+ix_2=\gamma(a+ib),\qquad x_3+ix_4=\delta(c+id).
\end{equation}
For Theorem~\ref{thm:mixed} we start with
\begin{equation}\label{eq:mixedbase}
 N-p=2H(a^2+b^2)
\end{equation}
and put $x_1+ix_2=(1+i)\gamma(a+ib)$. In both cases we have
$2^k$ pairwise nonassociate choices for $\gamma$.

\smallskip
\noindent\textit{Step 2. A mean square estimate.}
Write $x_1+ix_2=\zeta\gamma(a+ib)$ with $\zeta=1$ or $1+i$, and
$h=|\zeta|^2H$. Let $\pr(m)$ be $\log|m|$ if $|m|$ is prime and
zero otherwise. With the notation of Section~\ref{sec:setup}, put
\[
 \Delta_H(a,b)=\frac1{2^k}\sum_{\gamma\in\Gamma_H}
  \big(\pr(x_1)\pr(x_2)-\Sm(x_1)\Sm(x_2)\big),
\]
where $\Sm$ is the Siegel model. For the moduli chosen below,
Proposition~\ref{prop:plane} gives
\begin{equation}\label{eq:key}
 \sum_{\substack{|a|,|b|\le\sqrt{N/h}\\
            h(a^2+b^2)\equiv N\pmod J}}|\Delta_H(a,b)|^2
       \ll\frac N{hJ(\log N)^{90}}.
\end{equation}
Here $J=K$ in \eqref{eq:base} and $J=1$ in \eqref{eq:mixedbase}.
The diagonal terms are small since $2^k\ge(\log N)^{100}$.
Two different rotations give four pairwise linearly independent
forms in $a,b$. The generalized von Neumann inequality
\cite[(3.1)]{Manners} then allows us to use Leng's estimate
\cite[Theorem~7]{Leng} for the $U^3$-norm of $\Lambda-\Sm$.

For given $a,b$ with $a^2+b^2=t$ and $N-Ht=Ks>0$ there are
$r_2(s)$ choices of $c,d$ in \eqref{eq:base}. By Shiu's theorem
\cite[Theorem~1]{Shiu} we have
\[
 \sum_{\substack{Ht+Ks=N\\t,s\ge1}}r_2(t)r_2(s)^2
       \ll\frac{N}{HK}(\log N)^9.
\]
Thus we may use \eqref{eq:key} and Cauchy's inequality for each
pair of variables in turn. In \eqref{eq:mixedbase}, $a,b$ determine
$p$. We only need to estimate the number of points at which
$|\Delta_H(a,b)|>1/16$.

\smallskip
\noindent\textit{Step 3. Lower bounds for the model.}
For Theorem~\ref{thm:main}, fixing $\gamma,\delta$ in \eqref{eq:map}
gives two divisibility conditions on $x_1+ix_2,x_3+ix_4$. We use
Sardari's weighted asymptotic formula
\cite[proof of Theorem~1.6]{Sardari} and the fundamental lemma
\cite[Lemma~6.3]{IK} to obtain a lower bound $\gg N/(HK)$.
We then sum over $H,K$.

For Theorem~\ref{thm:mixed}, we first use the half-dimensional
sieve and switching to find primes $p$ for which every prime
factor of $t=(N-p)/(2H)$ is $1$ modulo $4$ and at least $N^\delta$.
Choose one representation $t=a^2+b^2$ for each such $p$.
Following \cite[Sections~6 and~7]{Sun}, we estimate the first two
moments of the number of admissible rotations on a larger set
of points. Averaging over $H$ controls the primes modulo which
two of the four forms become proportional. Since the prime
factors of $H$ are smaller than $N^\delta$, each $p$ determines
$H$ uniquely.

In Sections~\ref{sec:setup} and~\ref{sec:plane} we give the common
estimates for the two problems. We prove Theorem~\ref{thm:main}
in Sections~\ref{sec:reduction} and~\ref{sec:model}.
For Theorem~\ref{thm:mixed}, we construct the primes $p$ in
Section~\ref{sec:candidates}, estimate the determinants in
Section~\ref{sec:det} and complete the proof in Section~\ref{sec:moments}.

\section{Notation and Gaussian rotations}\label{sec:setup}

Let $N$ be a sufficiently large integer and put
\[
 X=\sqrt N,\qquad L=\log N,\qquad w=\log L,\qquad Y=\lceil2X\rceil.
\]
We take $B=0$ in the proof of Theorem~\ref{thm:main} and fix $B>0$
as in Theorem~\ref{thm:mixed} for the second problem. Implied
constants may depend on $B$. We use $p,s,l$ for primes in sums
and products over primes, $\varphi$ for Euler's totient function,
$\omega(m)$ for the number of distinct prime factors of $m$, and
$\chi_4$ for the nonprincipal character modulo $4$. Let
$e_P(x)=\exp(2\pi ix/P)$ and write $\E$ for the average over
a finite nonempty set. For papers listed with an arXiv version,
we refer to the numbering and pagination of that version.

\subsection{The Siegel model}
Let
\[
 z=\exp((\log Y)^{1/10}),\qquad W=\prod_{p\le z}p.
\]
By the Landau--Page theorem, in the form of \cite[Definition~4.3]{MTW},
there is at most one primitive
Dirichlet character $\chi$ of conductor $f\le z$ for which
\[
 L(\beta,\chi)=0,\qquad 1-\frac{1}{1000\log z}\le\beta<1.
\]
If such a character exists, it is real and nonprincipal.
Otherwise let $\chi=0$, $f=1$ and $\beta=1$.
If $f>1$, let $\ell$ be its largest prime factor. As in Sun
\cite[proof of Lemma~4.3]{Sun}, we have $\ell\to\infty$ along
the exceptional conductors. For large $N$ we have $\ell>3$,
$\ell\parallel f$, and the component of $\chi$ modulo $\ell$
is the Legendre symbol. The $2$-part of $f$ divides $8$.

Following Matthiesen, Ter\"av\"ainen and Wang
\cite[Definition~4.4]{MTW}, put
\begin{equation}\label{eq:model}
 \Sm(n)=\frac{W}{\varphi(W)}\1_{(n,W)=1}
               (1-\chi(n)n^{\beta-1})\qquad (1\le n\le Y).
\end{equation}
Let $\Lambda$ denote the von Mangoldt function and put
$\pr(n)=\1_{n\ {\rm prime}}\log n$ for $1\le n\le Y$.
For the moment extend these functions by zero outside $[1,Y]$.
By Mertens' theorem \cite[Theorem~429]{HW},
\begin{equation}\label{eq:sup}
 0\le\Sm(n)\ll\log z,\qquad 0\le\pr(n)\le\Lambda(n)\ll L.
\end{equation}

By Bertrand's postulate \cite[Theorem~418]{HW} we may fix a
prime $10Y<P<20Y$. We identify $[1,Y]\cap\Z$ with its image in
$\F_P$ and extend functions on this interval by zero to $\F_P$.
We use the normalizations of Eisner and Tao \cite[(4) and~(8)]{ET},
so that
\begin{align*}
 \|g\|_{U^3(\F_P)}^8
 &=\E_{x\in\F_P,\,\bh\in\F_P^3}
 \prod_{\omega\in\{0,1\}^3}
  \mathcal C^{|\omega|}g(x+\omega\cdot\bh),\\
 \|g\|_{U^3[Y]}&=\frac{\|g\|_{U^3(\F_P)}}
                        {\|\1_{[1,Y]}\|_{U^3(\F_P)}}.
\end{align*}
Here $\mathcal C$ denotes complex conjugation and
$|\omega|=\omega_1+\omega_2+\omega_3$.

We use Leng's estimate \cite[Theorem~7]{Leng} in the form
\cite[Proposition~4.6]{MTW} with $k=3$, $w=z$ and $N$ there
replaced by $Y$. For the prime weight see also Green and Sawhney
\cite[(4.17)]{GS}. By \cite[(5)--(8)]{ET}, for some absolute $c>0$,
\begin{align*}
 \|\pr-\Sm\|_{U^3(\F_P)}
 &\le\|\Lambda-\Sm\|_{U^3[Y]}+\|\Lambda-\pr\|_{L^2(\F_P)}\\
 &\ll\exp(-(\log z)^c)+Y^{-1/4}L^{3/2},
\end{align*}
where $L^2(\F_P)$ is normalized and $\Lambda-\pr$ is supported on
proper prime powers. Thus for $0<\kappa<\min\{1/10,c/10\}$,
\begin{equation}\label{eq:gowers}
 \|\pr-\Sm\|_{U^3(\F_P)}\ll\exp(-L^\kappa).
\end{equation}

Henceforth we extend $\pr$ and $\Sm$ evenly to $[-Y,Y]$, keeping
the value zero at $0$ and outside this interval. Bound
\eqref{eq:gowers} still holds by reflection and the triangle
inequality. We shall use \eqref{eq:sup} at $|n|$.
In particular, for $1\le |n|\le Y$,
\begin{equation}\label{eq:good}
 \begin{gathered}
 (n,W)=1,\quad \chi(|n|)=-1\ \text{ if } f>1
 \quad\Longrightarrow\quad \Sm(n)\ge W/\varphi(W).
 \end{gathered}
\end{equation}
Only coprimality is required when $f=1$.

\subsection{Choice of the moduli}
Put $\nu=\kappa/10$ and take
\[
 U=\exp(L^{\nu/2}),\qquad V=\exp(L^\nu),\qquad
 k=\left\lceil (100+B)\frac{\log L}{\log 2}\right\rceil.
\]
Let $\cP$ and $\cQ$ consist of the primes $p\equiv1\pmod4$,
$p\nmid Nf$, in $(U,V]$ and $(L^2,U]$, respectively. Denote by
$\cH$ and $\cK$ the sets of products of $k$ distinct primes of
$\cP$ and $\cQ$, respectively. For $H\in\cH$, $K\in\cK$ we have
\begin{equation}\label{eq:size}
 \begin{gathered}
 (H,K)=(HK,Nf)=1,\qquad\log(2HK)\le L^{2\nu},\\
 \sum_{p\mid H}\frac1p\le k/U,\qquad
 \sum_{p\mid K}\frac1p\le k/L^2.
 \end{gathered}
\end{equation}
All prime factors of $HK$ are less than $z$. By Williams
\cite[Theorem~1]{Williams} with modulus $4$,
\[
 S:=\sum_{p\in\cP}\frac1p=\frac{\nu}4\log L+O(1),\qquad
 \sum_{p\in\cQ}\frac1p=\frac{\nu}4\log L+O(\log\log L).
\]
Indeed the primes dividing $Nf$ cost $O(1/L)$ since
$\omega(Nf)\ll L$. Choosing the factors of $H$ successively gives
\[
 \frac{(S-k/U)^k}{k!}\le\cW:=\sum_{H\in\cH}\frac1H
 \le\frac{S^k}{k!}.
\]
Since $k\asymp_B S$ and $k^2=o(U)$, we have $\cW\sim S^k/k!$.
Applying the same argument to $\cK$ we obtain, for some $C_0=C_0(B)$,
\begin{equation}\label{eq:harm}
 \sum_{H\in\cH}\frac1H\gg L^{-C_0},\qquad
 \sum_{K\in\cK}\frac1K\gg L^{-C_0}.
\end{equation}

\subsection{Gaussian rotations}
For $D\in\cH\cup\cK$ and $p\mid D$ fix a factorization
$p=\pi_p\overline{\pi_p}$ in $\Z[i]$. Following Sun
\cite[(2.10)]{Sun}, put
\begin{equation}\label{def:Gamma}
 \Gamma_D=\left\{\prod_{p\mid D}\xi_p:
       \xi_p\in\{\pi_p,\overline{\pi_p}\}\right\}.
\end{equation}
By unique factorization in $\Z[i]$ \cite[Theorem~215]{HW},
the elements of $\Gamma_D$ are pairwise nonassociate and
\[
 G:=|\Gamma_D|=2^k\ge L^{100+B}.
\]
Let $\zeta=1$ for Theorem~\ref{thm:main} and $\zeta=1+i$ for
Theorem~\ref{thm:mixed}. For $\bu=(a,b)$ write $t(\bu)=a^2+b^2$.
For $\gamma\in\Gamma_D$ put $\zeta\gamma=u+iv$ and
\begin{equation}\label{eq:rot}
 \begin{aligned}
 A_\gamma(\bu)+iB_\gamma(\bu)&=\zeta\gamma(a+ib),\\
 A_\gamma(\bu)&=ua-vb,\qquad B_\gamma(\bu)=va+ub.
 \end{aligned}
\end{equation}
Thus $A_\gamma^2+B_\gamma^2=h\,t(\bu)$ with $h=|\zeta|^2D$.
For $g=\pr$ or $\Sm$ define
\[
 T_D(g;\bu)=\frac1G\sum_{\gamma\in\Gamma_D}
       g(A_\gamma(\bu))g(B_\gamma(\bu)),\qquad
 \Delta_D(\bu)=T_D(\pr;\bu)-T_D(\Sm;\bu).
\]
We suppress $\zeta$ in this notation.

We record two facts used below. First, for any odd prime $p$ and
$t_0\in\F_p^*$, Sun \cite[proof of Lemma~4.1]{Sun} gives
\begin{equation}\label{eq:binary}
 \#\{\bu\in\F_p^2:t(\bu)=t_0\}=p-\chi_4(p).
\end{equation}
Secondly, for $p\mid D$ the image of multiplication by
$\zeta\gamma$ modulo $p$ is one of the lines
$x_1=\pm\iota_p x_2$, where $\iota_p^2=-1$. Indeed the matrix
has determinant $h$ with $p\parallel h$ and rank one modulo $p$.
Its image is spanned by $(u,v)$ and its kernel by $(v,u)$.
Both vectors have norm zero modulo $p$. In particular
\begin{equation}\label{eq:kernel}
 p\mid D,\quad p\nmid t(\bu)\quad\Longrightarrow\quad
                 p\nmid A_\gamma(\bu)B_\gamma(\bu).
\end{equation}

\subsection{A divisor sum}
We shall use Shiu's theorem \cite[Theorem~1]{Shiu} with
$g(n)=\tau(n)^j$, $j=2,4,6$. Since $g(p^a)\le 2^{ja}$ and
$g(n)\ll_\eps n^\eps$, for $Z\ge2$, $(b,m)=1$ and $1\le m\le Z^{1/3}$
we have
\begin{equation}\label{eq:shiu}
 \sum_{\substack{n\le Z\\ n\equiv b\pmod m}}\tau(n)^j
 \ll \frac{Z}{\varphi(m)\log Z}
      \exp\left(2^j\sum_{\substack{p\le Z\\p\nmid m}}\frac1p\right)
 \ll \frac Zm(\log Z)^{2^j-1},
\end{equation}
by Mertens' theorem \cite[Theorems~427 and~429]{HW}.

\section{A mean square estimate for the Gaussian rotations}\label{sec:plane}
Let $D\in\cH\cup\cK$, $h=|\zeta|^2D$, and let $J$ be $1$ or a
member of the other family of moduli. Write
\[
 \cB_{D,J}=\{\bu=(a,b)\in\Z^2:|a|,|b|\le X/\sqrt h,\
                                      h\,t(\bu)\equiv N\pmod J\}.
\]

\begin{proposition}\label{prop:plane}
For either choice of $\zeta$ we have
\begin{equation}\label{eq:meansquare}
 \sum_{\bu\in\cB_{D,J}}|\Delta_D(\bu)|^2\ll\frac N{hJ}L^{-90}.
\end{equation}
\end{proposition}
\begin{proof}
For $p\mid J$ we have $p\equiv1\pmod4$ and $p\nmid Nh$.
By \eqref{eq:binary} there are $\varphi(J)$ admissible pairs
modulo $J$, also when $J=1$. Thus
\[
 |\cB_{D,J}|\ll J\left(\frac X{J\sqrt h}+1\right)^2\ll\frac N{hJ}
\]
by \eqref{eq:size}. Put
\[
 E_\gamma(\bu)=\pr(A_\gamma(\bu))\pr(B_\gamma(\bu))
               -\Sm(A_\gamma(\bu))\Sm(B_\gamma(\bu)).
\]
The diagonal terms in
\[
 \sum_{\bu\in\cB_{D,J}}|\Delta_D(\bu)|^2
 =\frac1{G^2}\sum_{\gamma,\gamma'\in\Gamma_D}
       \sum_{\bu\in\cB_{D,J}}E_\gamma(\bu)E_{\gamma'}(\bu)
\]
contribute $\ll NL^4/(hJG)\ll NL^{-96}/(hJ)$.

Suppose that $\gamma\ne\gamma'$ and put
\[
 (l_1,l_2,l_3,l_4)=(A_\gamma,B_\gamma,A_{\gamma'},B_{\gamma'}).
\]
Up to sign the determinants of the pairs of forms are
\begin{equation}\label{eq:det}
 h,\qquad |\zeta|^2\Re(\gamma\overline{\gamma'}),\qquad
             |\zeta|^2\Im(\gamma\overline{\gamma'}).
\end{equation}
They are nonzero, since a real or purely imaginary quotient
$\gamma/\gamma'$ would be a unit. Their absolute values are
at most $h<P$. Thus the forms are pairwise linearly independent
over $\F_P$.

We use the generalized von Neumann inequality in the form
\cite[(3.1)]{Manners}. For $g_j\colon\F_P\to\mathbb C$
and $\bh\in\F_P^2$ we have
\begin{equation}\label{eq:vn}
 \left|\E_{\bu\in\F_P^2}e_P(\bh\cdot\bu)
          \prod_{j=1}^4g_j(l_j(\bu))\right|
 \le \|g_1\|_{U^3(\F_P)}\prod_{j=2}^4\|g_j\|_\infty .
\end{equation}
Here the three singletons $\{l_2\}$, $\{l_3\}$, $\{l_4\}$ give
Cauchy--Schwarz complexity at most $2$ at $l_1$. We absorb
$e_P(\bh\cdot\bu)$ into $g_2,g_3$ by writing
$\bh\cdot\bu=\lambda_2 l_2(\bu)+\lambda_3 l_3(\bu)$.

For $\bu\in\cB_{D,J}$ we have $|l_j(\bu)|\le\sqrt h|\bu|
\le\sqrt{2N}<Y<P/2$, so reduction modulo $P$ preserves the
values of the weights. Let $\psi=\1_{\cB_{D,J}}$ on $\F_P^2$ and
$\widehat\psi(\bh)=\E_{\bu\in\F_P^2}\psi(\bu)e_P(-\bh\cdot\bu)$.
The box with the congruence condition is a disjoint union of
$\varphi(J)$ products of two arithmetic progressions of common
difference $J$. Each product is a proper progression of rank
two since $J=o(X/\sqrt h)$ and $2X/\sqrt h<P$. By Shao
\cite[Theorem~3.2]{Shao}, with $q=P$ and $r=s=2$ there,
\[
 \sum_{\bh\in\F_P^2}|\widehat\psi(\bh)|
 \ll\varphi(J)(\log P)^2\ll JL^2.
\]
Writing
\[
 E_\gamma=(\pr-\Sm)(l_1)\pr(l_2)+\Sm(l_1)(\pr-\Sm)(l_2)
\]
and similarly for $E_{\gamma'}$, each term contains a factor
$\pr-\Sm$. Applying \eqref{eq:vn} with this factor in the first
position, we obtain by Fourier inversion and \eqref{eq:gowers}
\begin{align*}
 \left|\sum_{\bu\in\cB_{D,J}}E_\gamma(\bu)E_{\gamma'}(\bu)\right|
 &\ll P^2L^3\|\pr-\Sm\|_{U^3(\F_P)}
                     \sum_{\bh\in\F_P^2}|\widehat\psi(\bh)|\\
 &\ll NJL^5\exp(-L^\kappa)\ll\frac N{hJ}L^{-100}.
\end{align*}
The last bound follows from $hJ^2\le\exp(2L^{2\nu})$ and
$2\nu<\kappa$. This proves \eqref{eq:meansquare}.
\end{proof}

\section{Representations by four prime squares}\label{sec:reduction}
In this section and Section~\ref{sec:model} we assume
$N\equiv4\pmod{24}$ and take $B=0$, $\zeta=1$.
For $H\in\cH$ and $K\in\cK$ put $\cM=N/(HK)$ and let
\[
 \cV=\{(\bu,\bv)\in\Z^2\times\Z^2:
       H|\bu|^2+K|\bv|^2=N,\ |\bu||\bv|\ne0\}.
\]
We shall estimate
\begin{equation}\label{eq:sum}
 \cS_{H,K}(g)=\sum_{(\bu,\bv)\in\cV}T_H(g;\bu)T_K(g;\bv)
\end{equation}
for $g=\pr$ and $\Sm$. The following two propositions suffice.

\begin{proposition}\label{prop:transfer}
For $H\in\cH$ and $K\in\cK$ we have
\begin{equation}\label{eq:transfer}
 \cS_{H,K}(\pr)=\cS_{H,K}(\Sm)+O(\cM L^{-38}).
\end{equation}
\end{proposition}

\begin{proposition}\label{prop:model}
For $H\in\cH$ and $K\in\cK$ we have
\[
 \cS_{H,K}(\Sm)\gg\cM.
\]
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $1\le n<N$ let $R_4(N;n)$ be the number of quadruples counted by
$R_4(N)$ with $p_1^2+p_2^2=n$. Thus
\[
 R_4(N)=\sum_{1\le n<N}R_4(N;n),\qquad
 R_4(N;n)\le r_2(n)r_2(N-n).
\]
Expanding the two averages in \eqref{eq:sum} gives
\[
 \cS_{H,K}(\pr)=
 \frac1{|\Gamma_H||\Gamma_K|}
 \sum_{\gamma\in\Gamma_H}\sum_{\delta\in\Gamma_K}
 \sum_{(\bu,\bv)\in\cV}\prod_{j=1}^4\pr(x_j),
\]
where the $x_j$ are given by \eqref{eq:map}. For fixed $\gamma,\delta$
this map is injective and
\[
 H\mid x_1^2+x_2^2,\qquad K\mid x_3^2+x_4^2.
\]
For any ordered quadruple of positive primes there are at most
$16$ choices of signs. The number of solutions with nonzero
coordinates and $|x_i|=|x_j|$ for some $i\ne j$ is at most
\[
 24\sum_{1\le t<\sqrt{N/2}}r_2(N-2t^2)\ll_\eps N^{1/2+\eps}.
\]
It follows from \eqref{eq:sup} that
\[
 \cS_{H,K}(\pr)\le 16L^4
 \sum_{\substack{1\le n<N\\ H\mid n,\ K\mid N-n}}R_4(N;n)
 +O_\eps(L^4 N^{1/2+\eps}).
\]
By Propositions~\ref{prop:transfer} and~\ref{prop:model} the left
hand side is $\gg\cM$. Since $\cM=N^{1-o(1)}$, we obtain
\[
 \sum_{\substack{1\le n<N\\ H\mid n,\ K\mid N-n}}R_4(N;n)
 \gg \frac{N}{HKL^4}.
\]
Summing over $H,K$ and using \eqref{eq:harm} gives
\begin{align}
 NL^{-4-2C_0}
 &\ll\frac N{L^4}\sum_{H\in\cH}\sum_{K\in\cK}\frac1{HK}\notag\\
 &\ll\sum_{1\le n<N}R_4(N;n)\tau(n)\tau(N-n).\label{eq:mult}
\end{align}
By Cauchy's inequality and $r_2(n)\le4\tau(n)$,
\begin{align*}
 \sum_{1\le n<N}R_4(N;n)\tau(n)^2\tau(N-n)^2
 &\le16\sum_{1\le n<N}\tau(n)^3\tau(N-n)^3\\
 &\le16\sum_{1\le n<N}\tau(n)^6\ll NL^{63},
\end{align*}
where we used \eqref{eq:shiu} with $j=6$ and $m=1$.
Applying Cauchy's inequality to \eqref{eq:mult}, we obtain
\[
 N^2L^{-8-4C_0}\ll R_4(N)NL^{63},\qquad
 R_4(N)\gg NL^{-71-4C_0}.\qedhere
\]
\end{proof}

\subsection{The contribution of the second pair of variables}

\begin{lemma}\label{lem:mult}
For the above $H,K$,
\[
 \sum_{\substack{Ht+Ks=N\\ t,s\ge1}} r_2(t)r_2(s)^2\ll \cM L^9.
\]
The same bound holds with the exponents $1,2$ interchanged.
\end{lemma}
\begin{proof}
By Cauchy's inequality the sum in the lemma is at most
\[
 \left(\sum_{\substack{1\le t\le N/H\\Ht\equiv N\pmod K}}r_2(t)^2\right)^{1/2}
 \left(\sum_{\substack{1\le s\le N/K\\Ks\equiv N\pmod H}}r_2(s)^4\right)^{1/2}.
\]
Since $(HK,N)=(H,K)=1$, both residue classes are reduced.
By \eqref{eq:size}, $K\le(N/H)^{1/3}$ and $H\le(N/K)^{1/3}$.
Using $r_2(n)\le4\tau(n)$ and \eqref{eq:shiu} with $j=2,4$, we obtain
\begin{align*}
 \sum_{\substack{t\le N/H\\Ht\equiv N\pmod K}}r_2(t)^2
 &\ll \frac{N}{HK}L^3=\cM L^3,\\
 \sum_{\substack{s\le N/K\\Ks\equiv N\pmod H}}r_2(s)^4
 &\ll \frac{N}{HK}L^{15}=\cM L^{15}.
\end{align*}
This proves the first assertion. Interchanging $H$ and $K$ gives
the second.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:transfer}]
By \eqref{eq:sum},
\begin{align*}
 \cS_{H,K}(\pr)-\cS_{H,K}(\Sm)
 &=\sum_{(\bu,\bv)\in\cV}\Delta_H(\bu)T_K(\pr;\bv)\\*
 &\quad+\sum_{(\bu,\bv)\in\cV}T_H(\Sm;\bu)\Delta_K(\bv).
\end{align*}
If $(\bu,\bv)\in\cV$, then $\bu\in\cB_{H,K}$ and $\bv\in\cB_{K,H}$.
For $\bu\in\cB_{H,K}$ let
\[
 m(\bu)=\#\{\bv\in\Z^2:(\bu,\bv)\in\cV\}.
\]
If $0<H|\bu|^2<N$, then
$m(\bu)=r_2((N-H|\bu|^2)/K)$. Otherwise $m(\bu)=0$.
It follows from Lemma~\ref{lem:mult} that
\[
 \sum_{\bu\in\cB_{H,K}}m(\bu)^2
 =\sum_{\substack{Ht+Ks=N\\t,s\ge1}}r_2(t)r_2(s)^2\ll \cM L^9.
\]
By \eqref{eq:sup}, Cauchy's inequality and
\eqref{eq:meansquare} with $(D,J)=(H,K)$, we have
\begin{align*}
 \left|\sum_{(\bu,\bv)\in\cV}\Delta_H(\bu)T_K(\pr;\bv)\right|
 &\ll L^2\sum_{\bu\in\cB_{H,K}}|\Delta_H(\bu)|m(\bu)\\
 &\ll L^2(\cM L^{-90})^{1/2}(\cM L^9)^{1/2}
 \ll \cM L^{-38}.
\end{align*}
Taking $(D,J)=(K,H)$ gives the same bound for the sum of
$T_H(\Sm;\bu)\Delta_K(\bv)$.
Adding the two estimates proves \eqref{eq:transfer}.
\end{proof}

\section{The lower bound for four squares}\label{sec:model}
We prove Proposition~\ref{prop:model}. We start with the counting formula needed for the sieve.

\subsection{Four squares in residue classes}\label{sec:sphere}
Write $F(\bx)=x_1^2+x_2^2+x_3^2+x_4^2$. For a condition
$\mathcal U$ modulo a power of $p$ put
\[
 \sigma_p(n;\mathcal U)
 =\lim_{h\to\infty}p^{-3h}
   \#\{\bx\bmod p^h:F(\bx)\equiv n\pmod{p^h},\ \bx\in\mathcal U\}.
\]
We write $\sigma_p(n)$ when there is no restriction on $\bx$.

We use the case $d=4$ of Sardari's weighted asymptotic formula
\cite[proof of Theorem~1.6, pp.~28--29]{Sardari}.
We specify the weight and the normalization of the local factors.
Take the centre $\mathbf a=(1/2,1/2,1/2,1/2)$ and a sufficiently
small fixed radius $\rho>0$. Let $\pi$ denote orthogonal projection
onto $\mathbf a^\perp$. On the unit sphere the weight in
\cite[(5.4)]{Sardari}, after scaling by $X$, has the form
\[
 w_0(\by)=2(\mathbf a\cdot\by)\,
      \psi(\pi\by/\rho)\1_{\mathbf a\cdot\by>1/2}
       \qquad (|\by|=1),
\]
where $\psi$ is a fixed nonnegative smooth function supported
near $\mathbf 0$ in $\mathbf a^\perp$, with $\psi(\mathbf 0)>0$.
We take $0\le w_0\le1$ with support in $(2/5,3/5)^4$ on the sphere.

We use only $m\le N^{1/100}$ with $8\parallel m$ and
$\br\in\Z^4$ with odd coordinates. For $m_p=v_p(m)$ write
\[
 \Sigma(n;m,\br)=\prod_p
 \sigma_p(n;\bx\equiv\br\bmod p^{m_p}).
\]
For $(r_1,r_2,r_3,r_4,m)=1$ we use the additive error term in
the proof cited above. In our notation it gives
\begin{equation}\label{eq:sphere}
 \sum_{\substack{F(\bx)=N\\\bx\equiv\br\pmod m}} w_0(\bx/X)
 =c_{w_0} N\Sigma(N;m,\br)+O_\eps(N^{3/4+\eps}),
\end{equation}
where $c_{w_0}>0$ is fixed. Indeed, the norm of the ball in
\cite[p.~4]{Sardari} is $\rho/m$, and the local factor there is
$p^{3m_p}\sigma_p(N;\bx\equiv\br\bmod p^{m_p})$.
The product of the factors $p^{3m_p}$ cancels $m^{-3}$ in the
main term. The error in dimension four on p.~28 of
\cite{Sardari} is
\[
 \ll_\eps (\rho/m)^3N
     \big((\rho/m)^3\sqrt N\big)^{-1/2}N^\eps
 \ll_\eps N^{3/4+\eps}.
\]
We do not use the lower bound (1.5) of \cite{Sardari}, for which
Remark~1.7 there discusses the parity of $N$.
A class without a local solution contributes zero. For $p\mid m$
any local solution in a primitive class is primitive at $p$.
For $p\nmid m$ the existence of a primitive local solution also
follows from the positivity of $u_p$ in Section~\ref{sec:local}.

We also need classes with
$g=(r_1,r_2,r_3,r_4,m)>1$, where $g$ is squarefree, $(g,6)=1$
and $(g,m/g)=1$.
As in \cite[Remark~1.7]{Sardari}, we need only consider $g^2\mid N$.
Putting $\bx=g\by$, we have
\[
 F(\by)=N/g^2,\qquad \by\equiv\br/g\pmod{m/g},\qquad
 \frac{\by}{\sqrt{N/g^2}}=\frac{\bx}{X}.
\]
The local change of variables gives
\[
 \Sigma(N;m,\br)=g^{-2}\Sigma(N/g^2;m/g,\br/g).
\]
Here the factor at $p\mid g$ is $p^{-2v_p(g)}$, as in
\cite[proof of Lemma~6.1, p.~22]{Sun}.
Since $m/g\le (N/g^2)^{1/100}$ and $N/g^2\equiv4\pmod{24}$,
\eqref{eq:sphere} follows for these classes too.

\subsection{The congruence conditions}
Fix $\gamma\in\Gamma_H$ and $\delta\in\Gamma_K$. Let
$\Pi(\bx)=x_1x_2x_3x_4$ and write $\mathcal L$ for the conditions
\begin{equation}\label{eq:lines}
 \gamma\mid x_1+ix_2,\qquad \delta\mid x_3+ix_4
 \quad\text{in }\Z[i].
\end{equation}
The map \eqref{eq:map} is a bijection between the solutions of
\eqref{eq:base} and those of $F(\bx)=N$ satisfying \eqref{eq:lines}.
Since $\Sm(0)=0$, \eqref{eq:sum} gives
\begin{equation}\label{eq:modelid}
 \cS_{H,K}(\Sm)=\frac1{|\Gamma_H||\Gamma_K|}
 \sum_{\gamma\in\Gamma_H}\sum_{\delta\in\Gamma_K}
 \sum_{\substack{F(\bx)=N\\\mathcal L}}\prod_{j=1}^4\Sm(x_j).
\end{equation}

For $p\mid H$, the first condition in \eqref{eq:lines} prescribes
the line $x_1=\pm\iota_p x_2$ modulo $p$ determined by the
Gaussian factor of $\gamma$ above $p$, as in
Section~\ref{sec:setup}. Similarly $p\mid K$ prescribes a line
for $x_3,x_4$. Since $HK$ is squarefree, these line conditions
are equivalent to \eqref{eq:lines}.

Let $\mathcal E$ denote the conditions
\begin{equation}\label{eq:sign}
 \chi(x_1)=\chi(x_2)=\chi(x_3)=\chi(x_4)=-1
\end{equation}
when $f>1$, with no restriction when $f=1$. By \eqref{eq:modelid}
and the nonnegativity of $\Sm$, it suffices to prove
\begin{equation}\label{eq:sieved}
 \sum_{\substack{F(\bx)=N,\ \mathcal L,\ \mathcal E\\
                         (\Pi(\bx),W)=1}} w_0(\bx/X)
       \gg \frac{N}{HK}\left(\frac{\varphi(W)}{W}\right)^4
\end{equation}
for every $\gamma,\delta$. Indeed, on the support of $w_0(\bx/X)$
each $x_j$ belongs to $[1,Y]$. Under the conditions in
\eqref{eq:sieved} we have $\Sm(x_j)\ge W/\varphi(W)$ by
\eqref{eq:good}.

\subsection{Local densities}\label{sec:local}
Let
\[
 u_p=\sigma_p(N;p\nmid \Pi(\bx)),\qquad \sigma_p=\sigma_p(N).
\]
For $p\mid HK$ put
$\lambda_p=\sigma_p(N;p\nmid \Pi(\bx),\ \mathcal L_p)$, where
$\mathcal L_p$ is the line prescribed by \eqref{eq:lines} at $p$.

For $p>2$ the unrestricted density is given by
T\'oth \cite[Corollary~8]{Toth} with four variables. See also
Sun \cite[proof of Lemma~6.1, p.~22]{Sun}. We have
\begin{equation}\label{eq:unrestricted}
 \sigma_p=(1-p^{-2})\sum_{j=0}^{v_p(N)}p^{-j}
 =1+\frac{\1_{p\mid N}}p+O(p^{-2}).
\end{equation}

We next record the corresponding formula for units. By
Mollahajiaghaei \cite[Theorem~6.2]{Mo}, $u_2=1/2$, since
$N\equiv4\pmod8$. For $p>2$ put $\epsilon_p=\chi_4(p)$ and
$A_{a,b}=\1_{(\frac{b-a}p)=1}$ for $a,b\in\F_p$. By Hensel's
lemma and \cite[Theorem~2.2, (2) and (5)]{Mo} with $k=4$,
\[
 p^3u_p=16(A^4)_{0,N},\qquad
 A^2=-A+\frac{p-\epsilon_p}{4}(J+\epsilon_p I),
\]
where $J$ is the all-ones matrix and $I$ is the identity matrix.
For the correction to the closed formula when $p\equiv1\pmod4$,
see Zhou and Feng \cite{ZF}. In our notation the formula is
\begin{equation}\label{eq:fourunits}
 \begin{aligned}
 p^3u_p={}&p^3-4p^2+5p-4-6\epsilon_p\\
 &+(p^2+6p\epsilon_p+1)\1_{p\mid N}
   -4(p\epsilon_p+1)\Big(\frac Np\Big).
 \end{aligned}
\end{equation}
In particular, as $N\equiv1\pmod3$, we have
\begin{equation}\label{eq:unit}
 u_3=\frac{16}{27},\qquad
 u_p=1-\frac4p+\frac{\1_{p\mid N}}p+O(p^{-2})\quad(p\ge5).
\end{equation}
For $p\ge5$ the right hand side of \eqref{eq:fourunits} is at least
$p^3-4p^2+p-14>0$.

Finally, suppose that $p\mid H$. There are $p-1$ unit pairs
on the prescribed line, and $x_1^2+x_2^2=0$ on this line. Write
$\nu_p(t)=\#\{(x,y)\in(\F_p^*)^2:x^2+y^2=t\}$. All unit solutions
lift nonsingularly. Since $p\equiv1\pmod4$ and $p\nmid N$,
Sun \cite[Lemma~4.1]{Sun} gives
\begin{equation}\label{eq:linefactor}
 \lambda_p=\frac{p-1}{p^3}\nu_p(N)
 =\frac{p-1}{p^3}\left(p-1-4\1_{(\frac Np)=1}\right)
 =\frac1p\left(1+O\left(\frac1p\right)\right).
\end{equation}
The same formula holds for $p\mid K$.

\subsection{The character conditions}
Put $m_0=\operatorname{lcm}(24HK,f)$.
Let $\cR$ consist of the residue vectors modulo $m_0$ satisfying
$\mathcal L$, $\mathcal E$ and $(\Pi(\bx),m_0)=1$.
Set
\[
 \Sg_0=\sum_{\br\in\cR}\prod_{p\mid m_0}
       \sigma_p(N;\bx\equiv\br\bmod p^{v_p(m_0)}).
\]

\begin{lemma}\label{lem:sign}
Uniformly in $\gamma,\delta$ we have
\begin{equation}\label{eq:sig0}
 \Sg_0\gg
 \prod_{p\mid HK}\lambda_p
 \prod_{\substack{p\mid m_0\\p\nmid HK}}u_p.
\end{equation}
\end{lemma}
\begin{proof}
For $f=1$ we have equality by the Chinese remainder theorem.
Suppose that $f>1$. The prime $\ell$ in Section~\ref{sec:setup}
satisfies $\ell\nmid HK$ and $\ell\parallel m_0$.
Fix the unit classes at the other prime
powers dividing $m_0$ subject to $\mathcal L$. Then
\eqref{eq:sign} is equivalent to
\[
 \left(\frac{x_j}{\ell}\right)=\eps_j\quad(1\le j\le4),
 \qquad \eps_j\in\{1,-1\},
\]
where the signs are determined by the fixed classes.
Choose $b_j\in\F_\ell^*$ with $(\frac{b_j}{\ell})=\eps_j$.

Putting $x_j=b_jy_j^2$ and applying the bounds for diagonal
equations \cite[Theorems~6.36 and~6.37]{LN}, we obtain
\begin{align*}
 &\#\{\bx\in(\F_\ell^*)^4:F(\bx)=N,\
              (\tfrac{x_j}{\ell})=\eps_j\ (1\le j\le4)\}\\*
 &\quad=\frac1{16}\#\{\by\in(\F_\ell^*)^4:
              b_1^2y_1^4+\cdots+b_4^2y_4^4=N\}\\*
 &\quad=\frac{\ell^3}{16}+O(\ell^2).
\end{align*}
Here we use Theorem~6.36 if $\ell\mid N$ and Theorem~6.37
otherwise. The solutions with a zero coordinate contribute
$O(\ell^2)$. All unit solutions lift nonsingularly, so the density
at $\ell$ with the prescribed signs is $1/16+O(1/\ell)\gg u_\ell$.
Summing over those classes proves \eqref{eq:sig0}.
\end{proof}

\subsection{Proof of the lower bound}
Let $W'=\prod_{p\le z,\,p\nmid m_0}p$. For $d\mid W'$ put
\[
 h(d)=\prod_{p\mid d}\left(1-\frac{u_p}{\sigma_p}\right),\qquad
 A_d=\sum_{\substack{F(\bx)=N,\ \bx\bmod m_0\in\cR\\d\mid \Pi(\bx)}}
          w_0(\bx/X).
\]
Take $D=N^{1/200}$. For $d\mid W'$ with $d\le D$ we have
$8\parallel m_0d$ and
$m_0d\le N^{1/100}$ by \eqref{eq:size} and $f\le z$. In each
residue class modulo $m_0d$ occurring in $A_d$ the common divisor
$g$ of Section~\ref{sec:sphere} divides $d$, and $d$ is squarefree
and coprime to $m_0$. For $p\mid d$ the condition $p\mid \Pi(\bx)$
has density $\sigma_p-u_p$. Summing
\eqref{eq:sphere} with $\eps=1/100$ over at most $(m_0d)^4$
classes gives
\begin{equation}\label{eq:Ad}
 A_d=\mathcal X h(d)+R_d,\qquad
 |R_d|\ll (m_0d)^4N^{3/4+1/100}\le N^{4/5},
\end{equation}
where
\[
 \mathcal X=c_{w_0} N\Sg_0\prod_{p\nmid m_0}\sigma_p.
\]

For $p\mid W'$ we have $0\le h(p)<1$ and
$h(p)=4/p+O(p^{-2})$ by \eqref{eq:unrestricted} and
\eqref{eq:unit}. For bounded $p\mid W'$ we have
$u_p\ge p^{-3}$ and $\sigma_p\ll1$. Thus Mertens' theorem
\cite[Theorem~427]{HW} gives, uniformly for $2\le u<v$,
\[
 \prod_{\substack{u\le p<v\\p\mid W'}}(1-h(p))^{-1}
 \le\left(\frac{\log v}{\log u}\right)^4
       \left(1+O\left(\frac1{\log u}\right)\right).
\]
Write $V_0=\prod_{p\mid W'}(1-h(p))$. Since
$\log D/\log z\to\infty$ and
$\sum_{d\mid W',\,d\le D}|R_d|\ll N^{4/5+1/200}$ by
\eqref{eq:Ad}, the
fundamental lemma \cite[Lemma~6.3]{IK} at level $D$ gives
\begin{multline}\label{eq:sieved-main}
 \sum_{\substack{F(\bx)=N,\ \mathcal L,\ \mathcal E\\(\Pi(\bx),W)=1}}
             w_0(\bx/X)\\
 =(1+o(1))\mathcal X V_0+O(N^{4/5+1/200}).
\end{multline}

By \eqref{eq:size} and \eqref{eq:linefactor},
\[
 \prod_{p\mid HK}\lambda_p
 =\frac1{HK}\left(1+O\left(\frac k{L^2}\right)\right).
\]
Also $\prod_{p>z}\sigma_p=1+o(1)$ by \eqref{eq:unrestricted},
since $\sum_{p\mid N,\,p>z}1/p\le L/(z\log z)$, as in
\cite[proof of Lemma~6.1]{Sun}.
By Section~\ref{sec:local}, $u_p>0$ for each $p$
and $u_p/(1-1/p)^4\ge1-O(p^{-2})$ for large $p$.
All prime factors of $m_0$ are at most $z$. Hence by
Lemma~\ref{lem:sign},
\begin{align*}
 \mathcal X V_0
 &=c_{w_0} N\Sg_0\prod_{\substack{p\le z\\p\nmid m_0}}u_p
       \prod_{p>z}\sigma_p\\*
 &\gg N\prod_{p\mid HK}\lambda_p
       \prod_{\substack{p\le z\\p\nmid HK}}u_p\prod_{p>z}\sigma_p\\*
 &\gg \frac{N}{HK}\left(\frac{\varphi(W)}{W}\right)^4 .
\end{align*}
The last expression is $N^{1-o(1)}$ by \eqref{eq:size} and
Mertens' theorem. Thus \eqref{eq:sieved-main} gives \eqref{eq:sieved}.
Inserting this bound into \eqref{eq:modelid} gives
$\cS_{H,K}(\Sm)\gg N/(HK)$. This proves Proposition~\ref{prop:model}.

\section{Primes for which the quotient is a sum of two squares}\label{sec:candidates}
We now turn to Theorem~\ref{thm:mixed}. In the rest of the paper
we assume that $N\equiv1,3\pmod6$ and take $B>0$, $\zeta=1+i$,
$H\in\cH$, $h=2H$ and $t=t(\bu)=a^2+b^2$. To obtain
\eqref{eq:mixedbase}, we apply the half-dimensional sieve and
switching as in \cite[Section~5]{Sun}. Here we apply the
Bombieri--Vinogradov theorem to the single prime $p$.

\subsection{The small primes}
Let
\begin{equation}\label{eq:M}
 M=4\prod_{\substack{3\le s\le w\\s\ne\ell}}s,\qquad Q_H=hM .
\end{equation}
We omit the condition $s\ne\ell$ when $f=1$. Thus $M\le L^2$
for large $N$, and $3\mid M$. For each $H$ fix one class $t_0=t_0(H)$
modulo $M$ such that
\begin{equation}\label{eq:t0}
 t_0\equiv1\pmod4,\qquad
 \left(\frac{ht_0}{s}\right)=-1,\quad ht_0\not\equiv N\pmod s
                         \quad(2<s\mid M).
\end{equation}
At $3$ we take $ht_0\equiv2\pmod3$, which is possible since
$N\equiv0,1\pmod3$. For each $s\ge5$ there are at least two
nonsquares. Thus $t_0$ exists and
\[
 (t_0,M)=(N-ht_0,Q_H)=1.
\]
If $t=a^2+b^2\equiv t_0\pmod M$, the coordinates in \eqref{eq:rot}
are odd, since $ht\equiv2\pmod4$. Neither coordinate is divisible
by an odd prime dividing $M$, by \eqref{eq:t0}.

Put $I=(N/3,N/2]$ and $J_0=\int_I\diff x/\log x$.
For $j=1,3$ let
\[
 \cR_j=\{s\text{ prime}:s\equiv j\pmod4,\ s\nmid Q_H\},\qquad
 g(s)=\frac{\1_{s\nmid N}}{s-1}\quad(s\nmid Q_H).
\]
Put
\[
 P_j(y)=\prod_{\substack{s<y\\s\in\cR_j}}s,\qquad
 V_j(y)=\prod_{s\mid P_j(y)}(1-g(s)).
\]
Extend $g$ multiplicatively to squarefree integers coprime to $Q_H$.
Fix $\tau_0=10^{-4}$, $0<\eta<\tau_0/4$, $0<\delta<\eta/3$ and put
\[
 z_3=N^{1/2-\eta},\quad z_1=N^\delta,\qquad
 \cY_H=\frac{J_0}{\varphi(Q_H)}V_3(z_3)V_1(z_1).
\]
For the sum over $H$ it will be convenient to put
\begin{equation}\label{eq:Y}
 \cY=\frac{J_0}{\varphi(2M)}
 \prod_{\substack{3\le s<z_3\\s\equiv3\ (4)\\s\nmid MN}}
      \left(1-\frac1{s-1}\right)
 \prod_{\substack{s<z_1\\s\equiv1\ (4)\\s\nmid MN}}
      \left(1-\frac1{s-1}\right).
\end{equation}
Since $H$ is coprime to $2MN$ and all its prime factors are
smaller than $z_1$, \eqref{eq:harm} and Mertens' theorem give
\begin{equation}\label{eq:Ysize}
 \cY_H=(1+o(1))\frac{\cY}H,\qquad
 \cY\gg\frac N{ML^2}\gg NL^{-4}.
\end{equation}

\begin{proposition}\label{prop:candidates}
For suitable fixed $\eta,\delta>0$, let $\cT_H$ be the primes
$p\in I$ such that $p\equiv N-ht_0\pmod{Q_H}$ and every
prime factor of $t=(N-p)/h$ is congruent to $1$ modulo $4$ and
at least $z_1$. Then
\begin{equation}\label{eq:candidates}
 \sum_{H\in\cH}|\cT_H|\gg\cY\cW .
\end{equation}
Moreover the sets $\cT_H$ are disjoint.
\end{proposition}

\subsection{The initial sieve}
For squarefree $d$ with $(d,Q_H)=1$ write
\[
 \sum_{\substack{p\in I\\p\equiv N-ht_0\pmod{Q_H}\\
                         p\equiv N\pmod d}}1
   =\frac{J_0}{\varphi(Q_H)}g(d)+R_H(d),
\]
where $p$ runs over primes. We claim that for fixed $\eps>0$
and $A>0$,
\begin{equation}\label{eq:BV}
 \sum_{H\in\cH}\ \sum_{\substack{d\le N^{1/2-\eps}\\(d,Q_H)=1}}
     \mu^2(d)|R_H(d)|\ll_{\eps,A}NL^{-A}.
\end{equation}
If $(d,N)>1$, both terms vanish, as $p>d$. Otherwise we have one
reduced residue class modulo $m=Q_Hd\le N^{1/2-\eps/2}$. Write
\[
 E(m)=\max_{(a,m)=1}\left|\pi(I;m,a)-J_0/\varphi(m)\right|,
\]
where $\pi(I;m,a)$ counts primes in $I$ congruent to $a$ modulo $m$.
There are at most $\tau(m)$ choices of $H$.
By the Bombieri--Vinogradov theorem
\cite[Theorem~1.1]{BV} and partial summation,
$\sum_m E(m)\ll_{\eps,A}NL^{-2A-10}$ in this range.
Here removing the proper prime powers costs
$O(N^{1-\eps/2}L^2)$ in the sum. Since $E(m)\ll N/m$,
\[
 \left(\sum_m\tau(m)E(m)\right)^2
 \le\sum_m E(m)\cdot\sum_m\tau(m)^2 E(m)
 \ll NL^{-2A-10}\cdot NL^4.
\]
Here $\sum_{m\le N}\tau(m)^2/m\ll L^4$ by \eqref{eq:shiu} with
$j=2$, modulus $1$ and partial summation. This proves \eqref{eq:BV}.

Let $\cS_H$ be the primes $p\in I$ in the prescribed progression
with $(t,P_1(z_1)P_3(z_3))=1$. Use the levels
\[
 D_3=N^{1/2-\eta/2},\quad D_1=N^{\eta/3},\qquad
 u=\frac{\log D_3}{\log z_3},\quad v=\frac{\log D_1}{\log z_1}.
\]
Since $g(s)\le1/s+O(s^{-2})$, Mertens' theorem in progressions
\cite[Theorem~1]{Williams} gives, uniformly in $H$ and $2\le a<b$,
\[
 \prod_{\substack{a\le s<b\\s\in\cR_j}}(1-g(s))^{-1}
 \le\left(\frac{\log b}{\log a}\right)^{1/2}
              \left(1+O\left(\frac1{\log a}\right)\right).
\]
We may therefore apply the vector sieve as in
\cite[Lemma~5.4 and the proof of Proposition~3.1]{Sun}, using
\cite[(B.1)--(B.2)]{FI} for $j=3$ and \cite[Lemma~6.3]{IK}
for $j=1$. The normalized upper and lower sums satisfy
\[
 F_3^+\le 2+o(1),\qquad
 F_3^-\ge\tfrac12\sqrt{u-1}-o(1),\qquad
 F_1^\pm=1+O(e^{-v}).
\]
Here $F_j^\pm=V_j(z_j)^{-1}\sum_d\lambda_{j,d}^\pm g(d)$,
where the weights are supported on $d\mid P_j(z_j)$, $d\le D_j$,
and $|\lambda_{j,d}^\pm|\le1$. As $D_1D_3=N^{1/2-\eta/6}$ and
$d_1d_3$ determines $d_1,d_3$, the total remainder is
$\ll_A NL^{-A}$ by \eqref{eq:BV}. The coefficient of $\cY_H$ in
the lower bound is
\[
 F_3^-F_1^+-F_3^+(F_1^+-F_1^-)
 \ge\tfrac12\sqrt{\eta/(1-2\eta)}-O(e^{-\eta/(3\delta)})-o(1).
\]
For each fixed $\eta$ choose $\delta$ sufficiently small. By
\eqref{eq:harm} and \eqref{eq:Ysize} we obtain, for some absolute $c_1>0$,
\begin{equation}\label{eq:first}
 \sum_H|\cS_H|\ge c_1\sqrt\eta\sum_H\cY_H .
\end{equation}

\subsection{Switching}
We first discard the terms of $\cS_H$ with $(t,H)>1$. For a given $H$ the
number is at most
\[
 \sum_{s\mid H}\left(\frac{N}{hMs}+1\right)
 \ll \frac{nk}{hMU}+k=o(\cY_H).
\]
Now $t\equiv1\pmod4$ and $z_3^3>t$. If $t$ has a prime factor
congruent to $3$ modulo $4$, it has exactly two such factors,
counted with multiplicity. Write
\[
 t=brs,\qquad z_3\le r\le s,\qquad r\equiv s\equiv3\pmod4,
 \quad b\le K_0:=N^{2\eta}/h.
\]
Here $r,s$ are prime, every prime dividing $b$ belongs to
$\cR_1\cap[z_1,K_0]$, and $(br,N)=1$ since $p=N-hbrs>br$.

Fix $b,r$ and put $Y_0=N^{\tau_0}$. We count positive integers
\[
 s\le N/(hbr),\qquad s\equiv t_0\overline{br}\pmod M
\]
for which $s$ and $N-hbrs$ are both primes greater than $Y_0$.
The number of these integers is
\begin{equation}\label{eq:sw}
 \ll\frac{N}{hMbr}
 \prod_{\substack{l<Y_0\\ l\ {\rm prime},\ l\nmid M}}(1-1/l)
 \ V_1(Y_0)V_3(Y_0)
 \prod_{l\mid b}(1-g(l))^{-1}+O(N^{1/100}).
\end{equation}
Indeed, at a prime $l\nmid M$ below $Y_0$, the polynomial
$s(N-hbrs)$ has one root if $l\mid HbN$ and two otherwise.
Here $r>Y_0$. For $l\nmid Hb$ the remaining proportion is
$(1-1/l)(1-g(l))$. For $l\mid Hb$ it is $1-1/l$.
The upper-bound sieve \cite[Lemma~6.3]{IK} applies with dimension
at most $2$ and level $N^{1/200}$. The errors in counting residue
classes are bounded in total by
$\sum_{d\le N^{1/200}}\mu^2(d)2^{\omega(d)}\ll N^{1/100}$.
This proves \eqref{eq:sw}.

Summing over $b$ contributes at most
\[
 \prod_{\substack{z_1\le l\le K_0\\l\in\cR_1,\ l\nmid N}}
 \left(1+\frac{1}{(l-1)(1-g(l))}\right)
 =\prod_{\substack{z_1\le l\le K_0\\l\in\cR_1}}(1-g(l))^{-1}.
\]
Thus these factors cancel out of $V_1(Y_0)$. Since all prime
divisors of $Q_H$ are below $K_0$ and $K_0\ge N^\eta$, we have
\begin{align*}
 \prod_{\substack{K_0<l<Y_0\\l\in\cR_1}}(1-g(l))
 &\ll\left(\frac{\log K_0}{\log Y_0}\right)^{1/2}\ll_{\tau_0}\sqrt\eta,\\
 V_3(Y_0)&\ll_{\tau_0} V_3(z_3),\qquad
 \sum_{z_3\le r\le\sqrt N}\frac1r\ll\eta .
\end{align*}
Here we used Mertens' theorem \cite[Theorem~1]{Williams} and
$\sum_{l\mid N,\,l>K_0}1/l\ll L/K_0$.
The first product in \eqref{eq:sw} is
$\ll_{\tau_0} M/(\varphi(M)L)$. Also $Q_H/\varphi(Q_H)\ge M/\varphi(M)$.
The total error for fixed $H$ is
$\ll K_0\sqrt N\,N^{1/100}=o(\cY_H)$. Hence
\[
 |\cS_H\setminus\cT_H|\ll_{\tau_0} \eta^{3/2}\cY_H+o(\cY_H).
\]
Choosing $\eta$ sufficiently small in \eqref{eq:first}, and then
$\delta$ as above, proves \eqref{eq:candidates}. Finally, for
$p\in\cT_H$ we have
\begin{equation}\label{eq:unique}
 H=\prod_{\substack{l\in\cP\\l\mid N-p}}l ,
\end{equation}
since $V<z_1$. This proves the disjointness assertion.

\section{Pairs of rotations modulo primes}\label{sec:det}
For $\gamma\ne\gamma'$ in $\Gamma_H$ put
\[
 D(\gamma,\gamma')=
 \left|\Re(\gamma\overline{\gamma'})\Im(\gamma\overline{\gamma'})\right|.
\]
By \eqref{eq:det} we have $1\le D(\gamma,\gamma')\le H^2$. For $s\nmid 2H$, two of the
four forms associated with the rotations are proportional modulo $s$
if and only if $s\mid D(\gamma,\gamma')$.

We give $\cH$ the probability measure $\mathbb P(H)=1/(H\cW)$.
Given $H$, choose $\gamma,\gamma'$ independently and uniformly in
$\Gamma_H$. Write $\mathbb P_*$ and $\E_*$ for probability and expectation
conditional on
$\gamma\ne\gamma'$. This conditioning does not change the law of $H$.
For $D=D(\gamma,\gamma')$ let
\[
 F(D)=\prod_{\substack{s\mid D\\s\nmid M}}\left(1+\frac{20}s\right),
 \qquad
 b(D)=
 \begin{cases}
  \1_{\ell\mid D},&f>1,\\
  0,&f=1 .
 \end{cases}
\]
\begin{lemma}\label{lem:average}
With this notation
\begin{equation}\label{eq:average}
 \E_*\big(F(D)-1+b(D)\big)=o(1).
\end{equation}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:average}]
Order the prime factors of $H$ uniformly at random. The probability
of an ordered tuple of distinct primes $r_1,\ldots,r_k\in\cP$
is proportional to $(r_1\cdots r_k)^{-1}$. Fix the two strings
of choices of conjugates, and take a position at which they differ.
Condition on all prime factors except the one at this position,
say $r$. Its distribution is proportional to $1/r$ on the remaining
primes, with normalizing sum $S+O(k/U)\asymp\log L$.

Up to conjugating $\pi_r$, we have
\[
 \gamma\overline{\gamma'}=\xi\pi_r^2,\qquad
      \Norm(\xi)=(H/r)^2,
\]
where $\xi$ is fixed and $\Norm$ denotes the Gaussian norm.
For any odd prime $s\nmid H/r$, write
$\xi=u+iv$ and $\pi_r=x+iy$. The condition $s\mid D$ becomes
\begin{equation}\label{eq:polys}
 \big(u(x^2-y^2)-2vxy\big)
 \big(v(x^2-y^2)+2uxy\big)\equiv0\pmod s .
\end{equation}
Each factor is a nonzero homogeneous quadratic over $\F_s$, so
at most four lines occur. For $s\le L^2$ the coprimality is automatic.

Let $d\le\exp(w^3)$ be odd and squarefree with prime factors at
most $L^2$. We claim that
\begin{equation}\label{eq:prob}
 \mathbb P_*(d\mid D)\ll C_1^{\omega(d)}/d
\end{equation}
for an absolute $C_1$. Indeed, for $U/2\le R\le V$ we have
$d=R^{o(1)}$. By \eqref{eq:polys} there are at most
$4^{\omega(d)}d$ classes of $x+iy$ modulo $d$. We need only unit
classes since $x^2+y^2=r\in(R,2R]$ is prime. By Pollack
\cite[Lemma~2.5]{Pollack} with field $\mathbb Q(i)$ and modulus
$d$ of norm $d^2$, the number of Gaussian primes of norm at
most $2R$ in each such class is $\ll R/(\Phi(d)\log(2R/d^2))$,
where
\[
 \Phi(d)=|(\Z[i]/d\Z[i])^\times|
       \ge d^2\prod_{s\mid d}(1-1/s)^2\ge d^2 3^{-\omega(d)} .
\]
Each permissible $r$ gives a different Gaussian prime. Thus
the sum of $1/r$ on $(R,2R]$ is $\ll 12^{\omega(d)}/(d\log R)$.
Summing over the dyadic intervals and dividing by $S+O(k/U)$
gives \eqref{eq:prob} with $C_1=12$, uniformly in the conditioning.

If $f>1$ and $\ell\le L^2$, \eqref{eq:prob} gives
$\E_* b(D)\ll1/\ell=o(1)$. If $\ell>L^2$ then $\ell\nmid H$ by
construction. The four lines in \eqref{eq:polys} contain
$O(R/\ell+\sqrt R)$ pairs with $|x|,|y|\le\sqrt{2R}$,
even without the primality condition. There are $O(L^\nu)$
dyadic intervals, so $\E_*b(D)\ll L^\nu(\ell^{-1}+U^{-1/2})=o(1)$.

The factors of $F(D)$ for $s>L^2$ contribute $1+o(1)$ uniformly,
since $\log D\le 2L^{2\nu}$. Expand the remaining product as a sum
of $20^{\omega(d)}/d$ over squarefree $d\mid D$ with $(d,M)=1$
and all prime factors at most $L^2$. For $d>\exp(w^3)$ this sum is
bounded by
\[
 e^{-w^2/2}\prod_{s\le L^2}
       \left(1+\frac{20s^{1/(2w)}}s\right)
 \ll e^{-w^2/2} w^{O(1)}=o(1).
\]
For $1<d\le\exp(w^3)$, \eqref{eq:prob} bounds the expectation by
\[
 \ll\left(\prod_{s\nmid M}(1+20C_1/s^2)-1\right)=o(1).
\]
Indeed, the least prime not dividing $M$ tends to infinity, also
when the prime $\ell$ is omitted. This proves \eqref{eq:average}.
\end{proof}

\section{The number of admissible rotations}\label{sec:moments}
For a fixed $H$ put
\[
 \cA_H=\{\bu\in\R^2:N-ht(\bu)\in I\},\qquad
 \vol(\cA_H)=\frac{\pi N}{6h}.
\]
Take a fixed $0<\alpha<\delta$, sufficiently small, and put $y=N^\alpha$.
Let $\cB_H$ consist of the integer points of $\cA_H$ such that
\begin{equation}\label{eq:ambient}
 t\equiv t_0\pmod M,\qquad P^-\big(t(N-ht)\big)\ge y .
\end{equation}
For each prime $p\in\cT_H$, choose one representation
$t=(N-p)/h=a^2+b^2$, possible by the sum of two squares theorem
\cite[Theorem~278]{HW}. Indeed every prime factor is $1$ modulo $4$. Since $t\equiv t_0\pmod M$
and $P^-(tp)\ge z_1>y$, this gives an injection of $\cT_H$ into
$\cB_H$. The purpose of enlarging the set is to count on $\cB_H$
using only congruences in two variables.

For $\gamma\in\Gamma_H$ let $Z_\gamma(\bu)$ be $1$ if
\begin{equation}\label{eq:Z}
 (A_\gamma B_\gamma,W)=1,\qquad
 \chi(|A_\gamma|)=\chi(|B_\gamma|)=-1\quad\text{if } f>1,
\end{equation}
and $0$ otherwise. Only the coprimality condition is imposed when
$f=1$. Put
\[
 \lambda=\begin{cases}1,&f=1,\\1/4,&f>1,\end{cases}\qquad
 \rho=\prod_{\substack{s\le z\\s\nmid M}}(1-1/s)^2,\qquad
 Z_H=\frac1G\sum_{\gamma\in\Gamma_H} Z_\gamma .
\]
We have $\rho\ge(\varphi(W)/W)^2\gg L^{-1/5}$.
Since $|A_\gamma|,|B_\gamma|<Y$ on $\cA_H$, \eqref{eq:good} gives
\begin{equation}\label{eq:model-lower}
 Z_H(\bu)\ge\tfrac12\lambda\rho
 \ \Longrightarrow\
 T_H(\Sm;\bu)\ge\left(\frac W{\varphi(W)}\right)^2
                  \tfrac12\lambda\rho\ge\tfrac18.
\end{equation}

\begin{proposition}\label{prop:bad}
For every $\epsilon>0$ we may choose $\alpha>0$ sufficiently small
so that, for all sufficiently large $N$,
\[
 \sum_{H\in\cH}\#\{\bu\in\cB_H:Z_H(\bu)<\tfrac12\lambda\rho\}
 \le\epsilon\cY\cW.
\]
\end{proposition}

\subsection{The main term without rotations}
Let $c_M=M^{-2}\#\{\bu\bmod M:t(\bu)\equiv t_0\pmod M\}$.
For $s\nmid M$ write
\[
 \Omega_s=\{\bu\in\F_s^2:s\nmid t(\bu)(N-ht(\bu))\},
 \qquad a_s=|\Omega_s|/s^2.
\]
A nonzero value of $t$ is taken $s-\chi_4(s)$ times over $\F_s$
by \eqref{eq:binary}. Modulo $4$ there are eight pairs with
$t\equiv1$. Hence
\begin{align}
 c_M&=\frac2M\prod_{2<s\mid M}(1-\chi_4(s)/s),\label{eq:cM}\\
 a_s&=(1-\chi_4(s)/s)(1-1/s)
         \left(1-\frac{\1_{s\nmid HN}}{s-1}\right).
 \label{eq:local}
\end{align}
In fact, among the $s-1$ nonzero values we remove $N/h$ precisely
when $s\nmid HN$. If $s\mid H$, then $s\nmid N$.
Set
\begin{equation}\label{eq:X}
 \cX_H=\vol(\cA_H)c_M\prod_{\substack{s<y\\s\nmid M}}a_s .
\end{equation}
For fixed $\alpha$ and large $N$, every prime divisor of $MH$ is
less than $z<y$. By \eqref{eq:cM}, \eqref{eq:local} and Mertens'
theorem we have
\begin{equation}\label{eq:compare}
 \cX_H\asymp\frac{N}{\varphi(Q_H)\log y}\,V_1(y)V_3(y),
 \qquad \cX_H\ll\alpha^{-2}\cY_H .
\end{equation}
Indeed, $\prod_{2<s<y}(1-\chi_4(s)/s)\asymp1$ and the factor from
$H/\varphi(H)$ is $1+o(1)$. The ratio
$V_1(y)V_3(y)/(V_1(z_1)V_3(z_3))$ is
$\ll\prod_{y\le s<N}(1-1/(s-1))^{-1}\ll1/\alpha$.
The constants in \eqref{eq:compare} are independent of $\alpha$.
Also $\cX_H=N^{1-o(1)}$ for each fixed $\alpha$.

\subsection{Local conditions from one or two rotations}
Let $\mathcal J\subset\Gamma_H$ have size $j=0,1$ or $2$. We have
$m=2j$ forms $l_1,\ldots,l_m$, two from each rotation. For $s\le z$,
$s\nmid M$, let $b_s(\mathcal J)$ be the proportion of $\Omega_s$
on which all these forms are nonzero. Write
\[
 \mathfrak b(\mathcal J)=\prod_{\substack{s\le z\\s\nmid M}}b_s(\mathcal J).
\]
For $s\mid M$ the forms are already units by \eqref{eq:t0}.
For $s\mid H$ we have $b_s(\mathcal J)=1$ by \eqref{eq:kernel},
since $t$ is a unit on $\Omega_s$.

Suppose $s\nmid MH$. Each line $l_i=0$ contains $s+O(1)$ points
of $\Omega_s$. On this line $t$ is a nonzero multiple of the square
of a parameter, so only the origin and at most two further points
are lost. Two distinct lines meet only at the origin. Consequently,
if the $m$ lines are distinct,
\begin{equation}\label{eq:bs}
 b_s(\mathcal J)=1-\frac m s+O(s^{-2}).
\end{equation}
For $j=1$ this always holds. For $j=2$ it holds unless
$s\mid D(\gamma,\gamma')$. At such a prime we use $b_s\le1$.
Since $\sum_{s\nmid M}s^{-2}=o(1)$ and $\sum_{s\mid H}1/s=o(1)$,
we obtain uniformly
\begin{align}
 \mathfrak b(\{\gamma\})&=(1+o(1))\rho,\label{eq:B1}\\
 \mathfrak b(\{\gamma,\gamma'\})&\le(1+o(1))\rho^2 F(D(\gamma,\gamma')) .
 \label{eq:B2}
\end{align}
Here we used $(1-1/s)^{-4}\le1+20/s$ for large $s$.
For all $j\le2$ we also have $\mathfrak b(\mathcal J)\gg\rho^j$, by the
union bound on the $m$ lines at every prime $s\nmid MH$.

\subsection{The signs and the sieve}
Put
\[
 S_H(\mathcal J)=\sum_{\bu\in\cB_H}\prod_{\gamma\in\mathcal J}Z_\gamma(\bu),
 \qquad E_\alpha=\exp(-c/\alpha)
\]
for an absolute constant $c>0$. We claim that
\begin{equation}\label{eq:moment}
 S_H(\mathcal J)=
 \cX_H \mathfrak b(\mathcal J)\lambda^j\big(1+O(E_\alpha)+o(1)\big)
\end{equation}
when $j\le1$, and also when $j=2$ and $b(D)=0$.
For $j=2$ and $b(D)=1$ the right hand side with $\lambda^j$
replaced by $1$ is an upper bound. All constants in $O(E_\alpha)$
are absolute, and $o(1)$ is uniform for fixed $\alpha$.

First impose all conditions at primes dividing $F_0=\operatorname{lcm}(M,f)$
by taking residue classes modulo $F_0$. For $f>1$ divide the annulus
$\cA_H$ into sectors along the lines $l_i=0$, so the signs
$\sign(l_i)$ are fixed in each sector. Boundary points on the lines
cannot satisfy the unit conditions. At each prime we first impose
all conditions except the character signs. Their joint density
modulo $F_0$ is
\[
 c_M\prod_{\substack{s\mid f\\s\nmid M}}a_s b_s(\mathcal J).
\]
All restrictions before imposing the signs are modulo $s$ at odd
primes and modulo $4$ at $2$. Any additional lifts to $F_0$ are free.

If $f>1$, fix the classes at all prime powers dividing $F_0$ other
than $\ell$. We have $\ell\nmid MH$, $\ell\parallel F_0$, and
the component of $\chi$ modulo $\ell$ is the Legendre symbol.
Thus the signs in \eqref{eq:Z} prescribe
\[
 \left(\frac{l_i(a,b)}{\ell}\right)=\eps_i,\qquad
 \eps_i\in\{1,-1\}\quad(1\le i\le m).
\]
If the lines are distinct modulo $\ell$, the number of pairs in
$\Omega_\ell$ with these signs is
\begin{equation}\label{eq:weil}
 2^{-m}\ell^2+O(\ell^{3/2}).
\end{equation}
Indeed, up to an error $O(\ell)$ the count equals
\[
 2^{-m}\sum_{b\in\F_\ell^*}\sum_{a\in\F_\ell}
 \prod_{i=1}^{m}\left(1+\eps_i\left(\frac{l_i(a,b)}{\ell}\right)\right).
\]
The error accounts for $b=0$, the zeros of the forms and the
complement of $\Omega_\ell$. Expand the product.
For each fixed $b\ne0$, a nonempty
product of the selected forms is a constant times a squarefree
polynomial in $a$ if at least one form depends on $a$. Its degree
is at most $4$, so Weil's bound \cite[Lemma~4.2]{Sun} gives
$O(\sqrt\ell)$. The exceptional product consisting of a single
multiple of $b$ sums to zero over $b\ne0$. This proves \eqref{eq:weil}. The proportion among the
admissible pairs is therefore $\lambda^j+O(\ell^{-1/2})$.
If two lines coincide modulo $\ell$, we simply drop the signs.

It remains to sieve over $s<y$ with $s\nmid F_0$. We remove the
classes outside $\Omega_s$ and, for $s\le z$, the zeros of the
$l_i$. The proportion removed is
\[
 g_{\mathcal J}(s)=
 \begin{cases}
 1-a_s b_s(\mathcal J),&s\le z,\\
 1-a_s,&s>z.
 \end{cases}
\]
For all sufficiently large $N$ this is at most $8/s$, since the sets $t=0$ and $N-ht=0$ together
have at most $3s+1$ points and there are at most four lines.
When $s\mid N$ the two sets coincide. In particular the
fundamental lemma applies with an absolute sieve dimension,
since all these primes exceed $w$. In fact, for $2\le a<b$ we have
\[
 \prod_{\substack{a\le s<b\\s<y,\ s\nmid F_0}}
       (1-g_{\mathcal J}(s))^{-1}
 \le \left(\frac{\log b}{\log a}\right)^8
                 \left(1+O\left(\frac1{\log a}\right)\right).
\]

For clarity, let $\cD$ denote one of the sectors, or the whole
annulus when no signs are imposed. In any given pair of classes
modulo $v$ the number of lattice points in $\cD$ is
\[
 \frac{\vol(\cD)}{v^2}+O\left(\frac{\sqrt{N/h}}v+1\right).
\]
Indeed, only the squares of side $v$ meeting the boundary can
contribute to the error. For squarefree $d\le N^{1/20}$ composed
of the sieving primes, take $v=F_0d$. Summing over at most $v^2$
classes gives the product of the prescribed density at $F_0$ and
$\prod_{s\mid d}g_{\mathcal J}(s)$ times $\vol(\cD)$, with error
$O(\sqrt N F_0d+(F_0d)^2)$. Since $F_0\le Mz=N^{o(1)}$, these
errors sum to $\ll N^{2/3}$. Apply the fundamental lemma
\cite[Lemma~6.3]{IK} at level $N^{1/20}$ with
$\log(N^{1/20})/\log y=1/(20\alpha)$. Its relative error is
$O(E_\alpha)$. There are $O(1)$ sectors, and the local estimate
\eqref{eq:weil} is uniform in their signs. Summing and using
$\cX_H \mathfrak b(\mathcal J)\ge N^{1-o(1)}$ proves \eqref{eq:moment}
and its upper-bound version.

\subsection{The variance and the proof of Theorem~\ref{thm:mixed}}
\begin{proof}[Proof of Proposition~\ref{prop:bad}]
Let
\[
 A_H=\frac1{G^2}
 \sum_{\substack{\gamma,\gamma'\in\Gamma_H\\\gamma\ne\gamma'}}
     \big(F(D(\gamma,\gamma'))-1+b(D(\gamma,\gamma'))\big).
\]
By Lemma~\ref{lem:average},
$\sum_H A_H/H=o(\cW)$. Equations \eqref{eq:B1} and \eqref{eq:moment}
give
\begin{align*}
 |\cB_H|&=\cX_H(1+O(E_\alpha)+o(1)),\\
 \sum_{\bu\in\cB_H} Z_H(\bu)
 &=\cX_H\lambda\rho(1+O(E_\alpha)+o(1)).
\end{align*}
In the second moment the diagonal contributes
$\ll\cX_H\rho/G=o(\cX_H\rho^2)$. For the other terms apply
\eqref{eq:B2} and \eqref{eq:moment}. Since
$F(D)b(D)\le F(D)-1+b(D)$ and $\lambda\ge1/4$, we get
\[
 \sum_{\bu\in\cB_H} Z_H(\bu)^2
 \le\cX_H(\lambda\rho)^2
          \big(1+O(E_\alpha+A_H)+o(1)\big).
\]
Subtracting twice the first moment times $\lambda\rho$ and
adding $|\cB_H|(\lambda\rho)^2$ yields
\[
 \sum_{\bu\in\cB_H}(Z_H(\bu)-\lambda\rho)^2
 \ll\cX_H(\lambda\rho)^2(E_\alpha+A_H+o(1)).
\]
Chebyshev's inequality now gives
\begin{align*}
 \sum_H\#\{\bu\in\cB_H: Z_H(\bu)<\tfrac12\lambda\rho\}
 &\ll\sum_H\cX_H(E_\alpha+A_H+o(1))\\
 &\ll\alpha^{-2}\big(e^{-c/\alpha}+o(1)\big)\cY\cW
\end{align*}
by \eqref{eq:Ysize} and \eqref{eq:compare}. Take $\alpha$ sufficiently
small, and then $N$ sufficiently large.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mixed}]
For each $p\in\cT_H$ use the single point $\bu\in\cB_H$ chosen
above. By Proposition~\ref{prop:candidates} we have at least
$c_2\cY\cW$ such points, counted with $H$, for some $c_2>0$.
Use Proposition~\ref{prop:bad} with $\epsilon=c_2/4$. At each of
the remaining points we have $T_H(\Sm;\bu)\ge1/8$ by
\eqref{eq:model-lower}. Since the integer points of $\cA_H$ belong
to $\cB_{H,1}$, Proposition~\ref{prop:plane} with
$(D,J,\zeta)=(H,1,1+i)$ gives
\[
 \sum_H\#\{\bu\in\cB_H:|\Delta_H(\bu)|>1/16\}
 \ll \sum_H\frac{N}{hL^{90}}
 \ll NL^{-90}\cW=o(\cY\cW).
\]
Thus at least $\tfrac12 c_2\cY\cW$ points satisfy
\begin{equation}\label{eq:success}
 \frac1G\sum_{\gamma\in\Gamma_H}
     \pr(A_\gamma(\bu))\pr(B_\gamma(\bu))\ge\frac1{16}.
\end{equation}
These points correspond to distinct primes $p$ by \eqref{eq:unique}.

For each such $p$, each summand in \eqref{eq:success} is at most $L^2$.
Thus there are at least $G/(16L^2)$ choices of $\gamma$
for which $|A_\gamma|$ and $|B_\gamma|$ are prime. They are unequal,
since equality would give $Ht=A_\gamma^2$, whereas $H>1$ is
squarefree and $(H,t)=1$. Each is less than $\sqrt N<p$.
For fixed $a+ib\ne0$ the map $\gamma\mapsto(1+i)\gamma(a+ib)$ is
injective. Taking absolute values and forgetting the order costs at
most a factor of eight. Thus
\[
 R_2(N-p)\ge\frac{G}{128L^2}\ge L^B.
\]
Finally $\cY\cW\gg_B NL^{-4-C_0}$ by \eqref{eq:harm} and \eqref{eq:Ysize}.
\end{proof}

\section*{AI disclosure}
GPT was used in the exploratory research and in the preparation of this manuscript.

\raggedbottom


\begin{thebibliography}{99}
\setlength{\itemsep}{0pt plus .25pt}
\setlength{\baselineskip}{10pt}

\bibitem{BGLM}
V. Blomer, L. Grimmelt, J. Li and S. L. Rydin Myerson,
\href{https://doi.org/10.1007/s00039-023-00635-w}{\textit{Additive problems with almost prime squares}},
Geom. Funct. Anal. \textbf{33} (2023), 1173--1242.
\bibitem{BF}
J. Br\"udern and \'{E}. Fouvry,
\href{https://doi.org/10.1515/crll.1994.454.59}{\textit{Lagrange's four squares theorem with almost prime variables}},
J. Reine Angew. Math. \textbf{454} (1994), 59--96.
\bibitem{Cai}
Y. Cai,
\href{https://doi.org/10.1142/S1793042110003812}{\textit{Lagrange's four squares theorem with variables of special type}},
Int. J. Number Theory \textbf{6} (2010), 1801--1817.
\bibitem{Ching}
T. W. Ching,
\href{https://doi.org/10.1016/j.jnt.2017.08.007}{\textit{Lagrange's equation with one prime and three almost-primes}},
J. Number Theory \textbf{183} (2018), 442--465.
\bibitem{ChingFour}
T. W. Ching,
\href{https://doi.org/10.1016/j.jnt.2019.11.002}{\textit{Lagrange's equation with almost-prime variables}},
J. Number Theory \textbf{212} (2020), 233--264.
\bibitem{ET}
T. Eisner and T. Tao,
\href{https://doi.org/10.1007/s11854-012-0018-2}{\textit{Large values of the Gowers--Host--Kra seminorms}},
J. Anal. Math. \textbf{117} (2012), 133--186,
\href{https://arxiv.org/abs/1012.3509v2}{arXiv:1012.3509v2}.
\bibitem{FI}
J. B. Friedlander and H. Iwaniec,
\href{https://doi.org/10.1007/s11511-009-0033-z}{\textit{Hyperbolic prime number theorem}},
Acta Math. \textbf{202} (2009), 1--19.
\bibitem{Greaves}
G. Greaves,
\href{https://doi.org/10.4064/aa-29-3-257-274}{\textit{On the representation of a number in the form $x^2+y^2+p^2+q^2$ where $p,q$ are odd primes}},
Acta Arith. \textbf{29} (1976), 257--274.
\bibitem{GS}
B. Green and M. Sawhney, \textit{Primes of the form $p^2+nq^2$},
\href{https://arxiv.org/abs/2410.04189v3}{arXiv:2410.04189v3}, 2026.
\bibitem{HW}
G. H. Hardy and E. M. Wright,
\textit{An Introduction to the Theory of Numbers}, fourth edition,
Clarendon Press, Oxford, 1960.
\bibitem{HBT}
D. R. Heath-Brown and D. I. Tolev,
\href{https://doi.org/10.1515/crll.2003.037}{\textit{Lagrange's four squares theorem with one prime and three almost-prime variables}},
J. Reine Angew. Math. \textbf{558} (2003), 159--224.
\bibitem{IK}
H. Iwaniec and E. Kowalski,
\textit{Analytic Number Theory}, Amer. Math. Soc. Colloq. Publ. \textbf{53},
American Mathematical Society, Providence, RI, 2004.
\bibitem{Kovalchik}
F. B. Koval'chik,
\href{https://doi.org/10.1007/BF01670575}{\textit{Some analogies of the Hardy--Littlewood equation}},
Zap. Nauchn. Sem. LOMI \textbf{116} (1982), 86--95,
English transl., J. Soviet Math. \textbf{26} (1984), 1887--1894.
\bibitem{KZ}
A. V. Kumchev and L. Zhao,
\href{https://doi.org/10.1112/S0025579315000285}{\textit{On sums of four squares of primes}},
Mathematika \textbf{62} (2016), 348--361.
\bibitem{Lagrange}
J.-L. Lagrange,
\textit{D\'emonstration d'un th\'eor\`eme d'arithm\'etique},
Nouveaux M\'emoires de l'Acad\'emie royale des sciences et belles-lettres
de Berlin, ann\'ee 1770 (1772), 123--133.
\bibitem{Leng}
J. Leng, \textit{Efficient equidistribution of nilsequences},
\href{https://arxiv.org/abs/2312.10772v5}{arXiv:2312.10772v5}, 2024.
\bibitem{Li}
H. Z. Li,
\href{https://doi.org/10.4064/aa134-1-1}{\textit{Sums of one prime and two prime squares}},
Acta Arith. \textbf{134} (2008), 1--9.
\bibitem{LN}
R. Lidl and H. Niederreiter,
\textit{Finite Fields}, second edition, Encyclopedia Math. Appl.
\textbf{20}, Cambridge University Press, Cambridge, 1997.
\bibitem{Manners}
F. Manners, \textit{True complexity and iterated Cauchy--Schwarz},
\href{https://arxiv.org/abs/2109.05731v1}{arXiv:2109.05731v1}, 2021.
\bibitem{MTW}
L. Matthiesen, J. Ter\"av\"ainen and M. Wang,
\href{https://doi.org/10.1112/mtk.70103}{\textit{Quantitative asymptotics for polynomial patterns in the primes}},
Mathematika \textbf{72} (2026), e70103,
\href{https://arxiv.org/abs/2405.12190v3}{arXiv:2405.12190v3}.
\bibitem{Mo}
M. Mollahajiaghaei,
\href{https://doi.org/10.1016/j.jnt.2016.06.013}{\textit{On the addition of squares of units modulo $n$}},
J. Number Theory \textbf{170} (2017), 35--45,
\href{https://arxiv.org/abs/1607.08837v1}{arXiv:1607.08837v1}.
\bibitem{Plaksin}
V. A. Plaksin,
\href{https://doi.org/10.1070/IM1982v018n02ABEH001389}{\textit{An asymptotic formula for the number of solutions of a nonlinear equation with prime numbers}},
Math. USSR-Izv. \textbf{18} (1982), 275--348.
\bibitem{Plaksin2}
V. A. Plaksin,
\href{https://doi.org/10.1070/IM1985v025n03ABEH001306}{\textit{An asymptotic formula for the number of representations of a natural number by a pair of quadratic forms, the arguments of one of which are prime}},
Math. USSR-Izv. \textbf{25} (1985), 551--572.
\bibitem{Pollack}
P. Pollack,
\href{https://doi.org/10.1017/S0305004115000614}{\textit{A Titchmarsh divisor problem for elliptic curves}},
Math. Proc. Cambridge Philos. Soc. \textbf{160} (2016), 167--189.
\bibitem{Sardari}
N. T. Sardari,
\href{https://doi.org/10.1215/00127094-2019-0007}{\textit{Optimal strong approximation for quadratic forms}},
Duke Math. J. \textbf{168} (2019), 1887--1927,
\href{https://arxiv.org/abs/1510.00462v4}{arXiv:1510.00462v4}.
\bibitem{BV}
A. Sedunova,
\href{https://doi.org/10.5802/jtnb.1098}{\textit{A logarithmic improvement in the Bombieri--Vinogradov theorem}},
J. Th\'eor. Nombres Bordeaux \textbf{31} (2019), 635--651.
\bibitem{Shao}
X. Shao,
\href{https://doi.org/10.1112/blms/bds115}{\textit{On character sums and exponential sums over generalized arithmetic progressions}},
Bull. Lond. Math. Soc. \textbf{45} (2013), 541--550,
\href{https://arxiv.org/abs/1206.0521v2}{arXiv:1206.0521v2}.
\bibitem{Shields}
P. J. Shields,
\textit{Some applications of sieve methods in number theory},
Ph.D. thesis, University of Wales, Cardiff, 1979.
\bibitem{Shiu}
P. Shiu,
\href{https://doi.org/10.1515/crll.1980.313.161}{\textit{A Brun--Titchmarsh theorem for multiplicative functions}},
J. Reine Angew. Math. \textbf{313} (1980), 161--170.
\bibitem{Sun}
Y.-C. Sun,
\textit{Lagrange's four-square theorem with two prime and two almost prime variables},
\href{https://arxiv.org/abs/2612.17112v1}{arXiv:2612.17112v1}, 2026.
\bibitem{Tian}
S. Tian, \href{https://doi.org/10.1007/s11139-025-01163-x}{\textit{Lagrange's four squares theorem and Chen's theorem}},
Ramanujan J. \textbf{68} (2025), Paper No. 8.
\bibitem{Toth}
L. T\'oth,
\textit{Counting solutions of quadratic congruences in several variables revisited},
J. Integer Seq. \textbf{17} (2014), Article 14.11.6,
\href{https://arxiv.org/abs/1404.4214v3}{arXiv:1404.4214v3}.
\bibitem{TZ}
K. M. Tsang and L. Zhao,
\href{https://doi.org/10.1515/crelle-2014-0094}{\textit{On Lagrange's four squares theorem with almost prime variables}},
J. Reine Angew. Math. \textbf{726} (2017), 129--171.
\bibitem{Williams}
K. S. Williams,
\href{https://doi.org/10.1016/0022-314X(74)90032-8}{\textit{Mertens' theorem for arithmetic progressions}},
J. Number Theory \textbf{6} (1974), 353--359.
\bibitem{ZF}
Y. Zhou and R. Feng,
\href{https://doi.org/10.1016/j.ffa.2025.102778}{\textit{On the addition of squares and cubes of units modulo $n$}},
Finite Fields Appl. \textbf{111} (2026), 102778.

\end{thebibliography}
\end{document}